\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb}
\usepackage{xurl}
\usepackage{booktabs}\usepackage{longtable}
\usepackage{placeins}\usepackage{float}\usepackage{array}
\usepackage{tikz}\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{conjecture}[theorem]{Conjecture}
\hypersetup{pdftitle={Halving the Eventown Bound: Even-cycle-intersecting families of permutations and exact values},pdfauthor={Kevin Buehler, supported by AI}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\repourl}{https://github.com/kbuehler17/eci-lean}
\newcommand{\repourlten}{https://github.com/kbuehler17/halving-the-eventown-bound}
\definecolor{cpre}{RGB}{120,130,145}
\definecolor{cvii}{RGB}{52,101,164}
\definecolor{cviii}{RGB}{115,70,160}
\definecolor{cix}{RGB}{0,122,100}
\definecolor{copen}{RGB}{200,110,40}
\title[Halving the Eventown bound]{Halving the Eventown Bound\\[4pt]
\normalfont\normalsize Even-cycle-intersecting families of permutations and exact values}
\date{Version 11, revision 14, 25 December 2026}
\author{Kevin Buehler, supported by AI}
\begin{document}
\sloppy
\begin{abstract}
Let $M(n)$ be the largest size of an even-cycle-intersecting family of permutations of $n$ points.
In January 2026, Nathan Lindzey proved that $M(n)\le2^{n-1}$, with equality whenever $n$ is a power
of two. We show that in every degree that is not a power of two the bound halves, to
$M(n)\le2^{n-2}$. We also prove the doubling bound $M(2m)\ge2^m M(m)$ for every $m\ge1$. Our results
increase the number of
known exact values among the first $32$ degrees from $9$ to $26$. The upper bound, the doubling
bound and both bounds of all $26$ exact values are formally proved in Lean~4. Among the first $32$
degrees, $n=13,21,25,26,27,29$ remain open. Finally, we prove that every coset of a Sylow
$2$-subgroup of $S_n$ contains an element of odd order, so the Sylow $2$-subgroups are
inclusion-maximal even-cycle-intersecting families. This result is also formally proved in Lean~4.
\end{abstract}
\maketitle

\begin{figure}[h]
\centering
\includegraphics[width=\textwidth]{eci-v10-fig1-v2.pdf}
\caption{The values $M(1),\dots,M(32)$: known before this paper (grey), first established in this paper (green), and open (red). Bounds are in Table~\ref{tab}.}\label{fig:grid}
\end{figure}

\section{Introduction and results}\label{sec:adds}
\emph{History.} The Eventown theorem \cite{MW} was proved by Berlekamp \cite{Be} in 1969 and, independently, by Graver \cite{Gr} in 1975:
a family of subsets of an $n$-element set in which every member and every pairwise intersection has
even size has at most $2^{\lfloor n/2\rfloor}$ members. Berlekamp's paper answered a question of
Erd\H{o}s; the bound $n$ for the companion Oddtown problem is contained in its proof, where, in the words of
Babai and Frankl, it ``seems to first have appeared'' \cite{BF}. The names Eventown and Oddtown
are those of the book of Babai and Frankl \cite{BF}, and Dewan \cite{De} has given a proof of the Eventown
theorem without linear algebra. For permutations, the study of intersection conditions goes back to
the theorem of Erd\H{o}s, Ko and Rado for sets \cite{EKR} and to Frankl and Deza \cite{FD}, who proved that
a family of permutations of $n$ points in which any two members agree somewhere has at most $(n-1)!$
members; Ellis, Friedgut and Pilpel \cite{EFP} proved the bound $(n-t)!$, conjectured by Frankl and
Deza, for families in which any two members agree in at least $t$ points, for $n$ large compared with $t$. Lindzey's theorem below, from his arXiv paper
``An Eventown Result for Permutations'' \cite{L}, is an Eventown result for permutations, with ``even''
referring to cycle lengths.

\medskip
\emph{Background.} Lindzey \cite{L} proved $M(n)\le2^{n-1}$ for every $n$, with equality when
$n$ is a power of $2$. This answers Körner's question on reversing families \cite[Conjecture~4]{E}
with $C=2$, and Lindzey states his belief that $C$ can be improved \cite[Section~6]{L}. He conjectured that
Sylow $2$-subgroups and their double-translates are the extremal families \cite[Conjecture~16]{L}.
Wilms \cite{W} found an ECI family of $32$ in $S_7$, refuting the size part of that conjecture, and
reported the maxima for $n\le6$ by exhaustive search. Cibulka's bound for reverse-free sets \cite{C}
gives a weaker, super-exponential bound for reversing families. Banerjee, Dewan and Mishra
\cite{BDM} call a family of permutations even-intersecting if any two distinct members agree in an
even number of points; this is a different condition from ECI, and the quantity they denote $M(n)$ is
not the $M(n)$ of this paper. In the other direction, the
$2^{\lfloor n/2\rfloor}$ products of subsets of $\lfloor n/2\rfloor$ disjoint transpositions form a
reversing family (Körner's construction, as reported in \cite[Section~1]{L}), so the largest reversing
family grows exponentially; Lindzey \cite[Section~1]{L} also reports exponential lower bounds
of Füredi, Kantor, Monti and Sinaimeri and of Harcos and Soltész, of growth rates $8^{n/5}$ and $4^{n/3}$.

\medskip
\noindent\emph{This paper} proves:
\begin{enumerate}
\item[(a)] $M(n)\le2^{n-2}$ for every $n\ge3$ that is not a power of $2$, and $M_A(n)\le2^{n-3}$
  (Theorem~\ref{thm:A}); in particular $M(n)\le2^{n-2}$ for every odd $n\ge3$ (Theorem~\ref{thm:main}),
  which has a second, elementary determinant proof that is checked in Lean~4;
\item[(b)] the bound $2^{n-2}$ for properly ECI families for every $n\ge3$, hence for reversing families
  for every $n\ge3$ (Theorem~\ref{thm:proper}); so for odd $n$ and for reversing families Lindzey's bound
  is halved, though the constant $C=2$ is unchanged;
\item[(c)] Lindzey's bound $2^{n-1}$ is attained only when $n$ is a power of $2$
  (Proposition~\ref{prop:eq});
\item[(d)] the parity reduction $M(n)=2M_A(n)$ (Proposition~\ref{prop:parity}), the product lemma
  $M(a+b-1)\ge\tfrac12M(a)M(b)$ (Lemma~\ref{lem:product}), its generalisation (Lemma~\ref{lem:gen}) with
  $M(n)\ge12\,M(n-5)$ (Corollary~\ref{cor:twelve}), and the doubling bound $M(2m)\ge2^mM(m)$
  (Theorem~\ref{thm:B});
\item[(e)] exact values: $M(n)=2^{n-2}$ for every odd $n$ with $n+1=2^i+2^j$ (Corollary~\ref{cor:exact}),
  for example $n=7,9,11,15,17,19,23,31$, and for every $n=2^rd$ with $d$ of that form
  (Corollary~\ref{cor:D}), for example $n=10,12,14,18,20,22,24,28,30$; so the conjecture $M(n)=2^{n-2}$
  for all $n\ge3$ that are not powers of $2$ holds once it holds for odd $n$ (Conjecture~\ref{conj:main});
\item[(f)] $1536\le M(13)\le2048$, with $1536$ optimal for the construction used, $3\cdot2^{22}\le
  M(26)\le2^{24}$, $M(21)\ge3\cdot2^{17}$ and $M(29)\ge2^{26}$, and $g(7)=20$ for the generalised product
  lemma (Remark~\ref{rem:g7});
\item[(g)] a short hand proof of $M(6)=16$, known before only by exhaustive search, and a formal Lean
  proof of it; the exact value $M(7)=32$: the family of $32$ is due to Wilms \cite{W}, and our upper bound shows that it is a maximum;
\item[(h)] a maximum ECI family in $S_5$ that is not a double-translate of a Sylow $2$-subgroup, so the
  characterisation in Conjecture~16 of \cite{L} fails already at $n=5$, and its size part fails for
  infinitely many $n$;
\item[(i)] a table of bounds for $n\le32$ (Table~\ref{tab}), with explicit families, a checker and Lean
  proofs (Section~\ref{sec:lean});
\item[(j)] every coset of a Sylow $2$-subgroup of $S_n$ contains an element of odd order
  (Theorem~\ref{thm:sylowcoset}), so a Sylow $2$-subgroup is an inclusion-maximal ECI family: it
  cannot be enlarged (Corollary~\ref{cor:sylowmax}); both are formally proved in Lean~4
(Section~\ref{sec:lean}).
\end{enumerate}
Of the $32$ values $M(1),\dots,M(32)$, $9$ were known before this paper ($n=1,2,3,4,5,6,8,16,32$) and
$17$ were first established in this paper, so $26$ are now known exactly (Figure~\ref{fig:grid}, Table~\ref{tab}). The open cases
are $n=13,21,25,26,27,29$. We conjecture that $M(n)=2^{n-2}$ for every $n\ge3$ that is not a power
of $2$ (Conjecture~\ref{conj:main}).
Version~10 \cite{V10} consolidated versions~7, 8 and~9 \cite{V7,V8,V9} into one paper, and this version
adds the Lean proofs of Theorem~\ref{thm:sylowcoset} and Corollary~\ref{cor:sylowmax};
Appendix~\ref{sec:history} lists what each version added. Theorems~\ref{thm:A} and~\ref{thm:B} and the nine new even-degree exact
values listed above first appeared in this work; we have not found them in any work by other authors listed in the references.

\section{Statements}

A family $F\subseteq S_n$ is \emph{even-cycle-intersecting} (ECI) if $\sigma^{-1}\pi$ has a cycle of
even length for all distinct $\sigma,\pi\in F$. Since $\sigma^{-1}\pi$, $\pi\sigma^{-1}$ and their
inverses have the same cycle type, the choice of convention does not matter. Write $M(n)$ for the
maximum size of an ECI family in $S_n$, and $M_A(n)$ for the maximum inside the alternating group
$A_n$. Lindzey \cite{L} proved $M(n)\le 2^{n-1}$ for every $n$, with
equality when $n$ is a power of $2$ (Sylow $2$-subgroups and their double-translates). The problem has
two sources. Körner asked, in a conjecture communicated by Ellis \cite[Conjecture~4]{E}, whether a
\emph{reversing} family (for all distinct $\sigma,\pi\in F$ there are $i\neq j$ with
$\sigma(i)=\pi(j)$ and $\sigma(j)=\pi(i)$) has at most $C^n$ members for an absolute constant $C$. A
reversing family is ECI, because $\pi^{-1}\sigma$ has the $2$-cycle $(i\,j)$, so Lindzey's theorem
answers Körner with $C=2$. Lindzey also
conjectures that the Sylow $2$-subgroups and their double-translates are the extremal ECI families
\cite[Conjecture~16]{L}; Alexander Wilms \cite{W} refuted the size part of this at $n=7$ with a family
of $32$.

\begin{theorem}\label{thm:A}
Let $n\ge3$ be an integer that is not a power of $2$. Every ECI family $F\subseteq S_n$ satisfies
\[
  |F|\le2^{n-2},\qquad |F\cap A_n|\le2^{n-3},\qquad |F\setminus A_n|\le2^{n-3}.
\]
\end{theorem}

\begin{theorem}\label{thm:B}
For every $m\ge1$, $M(2m)\ge2^m\,M(m)$. Consequently, if $n=2^rd$ with $d$ odd, then
$M(n)\ge2^{n-d}M(d)$.
\end{theorem}

\begin{corollary}\label{cor:D}
Let $n\ge3$ be not a power of $2$, and write $n=2^rd$ with $d$ odd. If $M(d)=2^{d-2}$, then
$M(n)=2^{n-2}$. In particular $M(n)=2^{n-2}$ for $n=6,10,12,14,18,20,22,24,28,30$, and
$3\cdot2^{22}\le M(26)\le2^{24}$.
\end{corollary}
\begin{proof}
The upper bound is Theorem~\ref{thm:A}. By Theorem~\ref{thm:B}, $M(n)\ge2^{n-d}2^{d-2}=2^{n-2}$. The
listed $n$ have $d=3,5,3,7,9,5,11,3,7,15$, all with $M(d)=2^{d-2}$ (Corollary~\ref{cor:exact}). For
$n=26$, $d=13$ and $M(13)\ge1536$ (Proposition~\ref{prop:13}).
\end{proof}

Write $s_2(n)$ for the number of ones in the binary expansion of $n$.

\begin{conjecture}\label{conj:main}
For every $n\ge1$, $M(n)=2^{\,n-\min(s_2(n),2)}$. That is, $M(n)=2^{n-1}$ when $n$ is a power of $2$,
and $M(n)=2^{n-2}$ otherwise.
\end{conjecture}

The upper bounds are proved: by Lindzey \cite{L} when $n$ is a power of $2$, and by
Theorem~\ref{thm:A} otherwise. So Conjecture~\ref{conj:main} is a statement about constructions
only. It holds when $n$ is a power of $2$ \cite{L}. By Corollary~\ref{cor:D} it reduces to odd $n$. It holds for every odd $n\ge3$ such that $n+1$
has at most two ones in binary (Corollary~\ref{cor:exact}), and for $2^r$ times such an $n$
(Corollary~\ref{cor:D}); among $n\le32$ it is open exactly for $n=13,21,25,26,27,29$
(Table~\ref{tab}). A Sylow $2$-subgroup of $S_n$ has order $2^{n-s_2(n)}$, so Conjecture~16 of
\cite{L} predicts $M(n)=2^{n-s_2(n)}$; Conjecture~\ref{conj:main} says that it matters only whether $n$ has exactly one binary one, or more than one. The first open case is $n=13$; see the end of Section~\ref{sec:remarks}.

For odd $n$ we record the special case separately, because it has an elementary real proof that is
formalised in Lean.

\begin{theorem}\label{thm:main}
Let $n\ge 3$ be odd. Every ECI family $F\subseteq S_n$ satisfies $|F|\le 2^{n-2}$.
\end{theorem}

Theorem~\ref{thm:A} contains Theorem~\ref{thm:main}, since an odd $n\ge3$ is not a power of $2$. The
real determinant argument (Appendix~\ref{sec:oldB}) gives Theorem~\ref{thm:main} directly, and also
the following.
Call $F$ \emph{properly} ECI if for all distinct $\sigma,\pi\in F$ the permutation $\sigma^{-1}\pi$
has a cycle of even length $L<n$.

\begin{theorem}\label{thm:proper}
Let $n\ge 3$. Every properly ECI family $F\subseteq S_n$ satisfies $|F|\le 2^{n-2}$. In particular every
reversing family in $S_n$ has at most $2^{n-2}$ members.
\end{theorem}

For $n$ a power of $2$ this is the only case of the bound $2^{n-2}$ we know: Sylow $2$-subgroups show
$M(n)=2^{n-1}$ there, and their quotients include $n$-cycles. For even $n$ the bound of
Theorem~\ref{thm:proper} is attained whenever $n=2^i+2^j$ with $i,j\ge1$: the direct product of Sylow
$2$-subgroups of $\Sym(2^i)$ and $\Sym(2^j)$, acting on two blocks, has order $2^{n-2}$ and contains no
$n$-cycle.

\begin{proposition}[Parity reduction]\label{prop:parity}
For $n\ge2$, $M(n)=2M_A(n)$.
\end{proposition}

\begin{proposition}[Lindzey's bound is attained only at powers of $2$]\label{prop:eq}
Let $n\ge1$. If an ECI family $F\subseteq S_n$ has $|F|=2^{n-1}$, then $n$ is a power of $2$, and
every point is sent to every point by exactly $|F|/n$ members of $F$. Consequently $M(n)\le2^{n-1}-2$
whenever $n$ is not a power of $2$.
\end{proposition}
For odd $n$, and by Theorem~\ref{thm:A} for every $n$ that is not a power of $2$, this is superseded;
its proof is independent of Theorem~\ref{thm:A} and is formalised.

\begin{lemma}[Product lemma]\label{lem:product}
Let $X$ and $Z$ be finite sets with $X\cap Z=\{s\}$, $|X|=a\ge2$, $|Z|=b\ge1$. Let $A$ be an ECI family
in $\Alt(X)$ and $Q$ an ECI family in $\Sym(Z)$, both viewed inside $\Sym(X\cup Z)$. Then
$AQ=\{\alpha q:\alpha\in A,\ q\in Q\}$ is ECI and has $|A|\,|Q|$ members. Consequently
\[
  M(a+b-1)\ \ge\ \tfrac12\,M(a)\,M(b)\qquad(a\ge2,\ b\ge1).
\]
\end{lemma}

\begin{lemma}[Generalised product lemma]\label{lem:gen}
Let $X$ and $Z$ be finite sets with $X\cap Z=\{s\}$. Let $A\subseteq\Sym(X)$ be an ECI family such that
for all distinct $\alpha,\beta\in A$ the quotient $\alpha^{-1}\beta$ has an even cycle not containing
$s$, and let $Q\subseteq\Sym(Z)$ be ECI. Then $AQ$ is ECI and has $|A|\,|Q|$ members.
\end{lemma}
Lemma~\ref{lem:product} is the case $A\subseteq\Alt(X)$: there every nonidentity quotient is even with an
even cycle, so it has at least two even cycles, and at most one contains $s$. Let $g(a)$ be the largest
size of a family $A$ on $a$ points satisfying the hypothesis of Lemma~\ref{lem:gen} for some point
$s$. Then $g(a)\ge\tfrac12M(a)$ (take $A$ in $\Alt(X)$) and $g(a)\ge M(a-1)$ (take $A$ fixing $s$), so
Lemma~\ref{lem:gen} contains Lemma~\ref{lem:product} and gives $M(a+b-1)\ge g(a)\,M(b)$.

\begin{corollary}\label{cor:twelve}
$g(6)\ge12$. Hence $M(n)\ge12\,M(n-5)$ for $n\ge6$; in particular $M(13)\ge12\cdot2^{7}=1536$ and
$M(21)\ge12\cdot2^{15}=3\cdot2^{17}$.
\end{corollary}

\begin{corollary}\label{cor:exact}
$M(n)=2^{n-2}$ for every odd $n\ge3$ such that $n+1=2^i+2^j$ with $i,j\ge1$, that is
$n=3,5,7,9,11,15,17,19,23,31,33,35,39,47,63,\dots$. Moreover $M(n)=2^{n-1}$ for $n$ a power of $2$
\cite{L}.
\end{corollary}

\begin{proposition}\label{prop:13}
$1536\le M(13)\le 2048$.
\end{proposition}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:A}
Fix an odd prime $p$ dividing $n$; it exists because $n$ is not a power of $2$. Work over $K=\F_p$
with the dot product $\langle x,y\rangle=\sum_ix_iy_i$ on $K^n$, and let $S_n$ act by
$ge_i=e_{g(i)}$. Put $\mathbf 1=(1,\dots,1)$ and $d=n-2$.

\emph{Step 1: a nondegenerate space of dimension $n-2$.} Let $U=\{x:\sum_ix_i=0\}=\mathbf 1^{\perp}$.
Since $p\mid n$, $\langle\mathbf1,\mathbf1\rangle=0$, so $\mathbf 1\in U$. The dot product is
nondegenerate on $K^n$, so $U^\perp=K\mathbf 1$ and the radical of the form restricted to $U$ is
$U\cap U^{\perp}=K\mathbf1$. Hence $W=U/K\mathbf1$ has dimension $d$ and carries a nondegenerate
symmetric form $B$. Permutations preserve $U$, $\mathbf1$ and the form, so $S_n$ acts on $W$ by
isometries. For a transposition $t=(i\,j)$ let $r_t\in W$ be the class of $e_i-e_j$ (for $i<j$). Then
$B(r_t,r_t)=2\ne0$, and for $x\in U$ we have $tx=x-(x_i-x_j)(e_i-e_j)$, that is
\begin{equation}\label{eq:refl}
  tv=v-B(r_t,v)\,r_t\qquad(v\in W).
\end{equation}

\emph{Step 2: Clifford matrices.} Since $p$ is odd and $B$ is nondegenerate, $W$ has an orthogonal
basis $b_1,\dots,b_d$ with $q_i=B(b_i,b_i)\ne0$ (a nonzero symmetric form in odd characteristic has a
nonisotropic vector, by polarisation; split it off and induct). On $K^{2^d}$, with basis $z_S$
indexed by subsets $S\subseteq\{1,\dots,d\}$, define
\[
  C_iz_S=(-1)^{|\{j\in S:\,j<i\}|}\,q_i^{[i\in S]}\,z_{S\triangle\{i\}},\qquad
  C\Bigl(\sum_iv_ib_i\Bigr)=\sum_iv_iC_i .
\]
Applying $C_i$ twice returns to $z_S$ with factor $q_i$, so $C_i^2=q_iI$. For $i<j$, toggling $i$
changes the sign produced by $C_j$ and toggling $j$ does not change the sign produced by $C_i$, so
$C_iC_j=-C_jC_i$. By bilinearity,
\begin{equation}\label{eq:cliff}
  C(v)C(w)+C(w)C(v)=2B(v,w)I\qquad(v,w\in W).
\end{equation}
Let $\mathcal A$ be the span of the $2^d$ products $C_{i_1}\cdots C_{i_k}$ with $i_1<\dots<i_k$, and
$\mathcal A_0$, $\mathcal A_1$ the spans of those with $k$ even, odd; each has dimension at most
$2^{d-1}$. By the relations above, a product of $k$ matrices of the form $C(v)$ lies in
$\mathcal A_{k\bmod2}$. Every $C_i$ maps $z_S$ to a multiple of $z_{S\triangle\{i\}}$, so the elements
of $\mathcal A_1$ exchange the spans of $\{z_S:|S|\text{ even}\}$ and $\{z_S:|S|\text{ odd}\}$ and have
trace $0$.

\emph{Step 3: lifting permutations.} For a transposition $t$ put $R_t=C(r_t)$. By \eqref{eq:cliff},
$R_t^2=2I$, and for $v\in W$,
\[
  R_tC(v)R_t^{-1}=\tfrac12R_tC(v)R_t=\tfrac12\bigl(-C(v)R_t+2B(r_t,v)I\bigr)R_t
  =-C(v)+B(r_t,v)C(r_t)=-C(tv),
\]
using \eqref{eq:refl}. For each $\sigma\in S_n$ fix a factorisation $\sigma=t_1\cdots t_k$ into
transpositions and put $X_\sigma=R_{t_1}\cdots R_{t_k}$. Then $X_\sigma$ is invertible,
$X_\sigma\in\mathcal A_{k\bmod2}$, $X_\sigma^{-1}=2^{-k}R_{t_k}\cdots R_{t_1}$ lies in the same part,
and
\begin{equation}\label{eq:lift}
  X_\sigma C(v)X_\sigma^{-1}=\sgn(\sigma)\,C(\sigma v).
\end{equation}
No compatibility between factorisations is needed. For $\sigma,\pi\in S_n$ let
$Y=X_\sigma^{-1}X_\pi$ and $g=\sigma^{-1}\pi$. Applying \eqref{eq:lift} to $\pi$ and to $\sigma$ (in
the form $X_\sigma^{-1}C(u)X_\sigma=\sgn(\sigma)C(\sigma^{-1}u)$) gives
$YC(v)Y^{-1}=\sgn(g)\,C(gv)$.

\emph{Step 4: an even cycle kills the trace.} Suppose $g$ has an even cycle. If $g$ is odd, then
$Y\in\mathcal A_1$ and $\tr Y=0$. If $g$ is even, let $(c_1\,c_2\,\cdots\,c_{2a})$ be an even cycle of
$g$, with $g(c_k)=c_{k+1}$, and let $v,w\in W$ be the classes of
\[
  e_{c_1}-e_{c_2}+e_{c_3}-\dots-e_{c_{2a}}\quad\text{and}\quad\tfrac12(e_{c_1}-e_{c_2}).
\]
Both representatives lie in $U$. Then $gv=-v$ and $B(v,w)=\tfrac12(1+1)=1$ (so in particular $v\neq0$,
even when the cycle is an $n$-cycle). Hence $YC(v)Y^{-1}=-C(v)$, that is $YC(v)=-C(v)Y$, and by
\eqref{eq:cliff} and the cyclicity of the trace
\[
  2\tr Y=\tr\bigl(YC(v)C(w)\bigr)+\tr\bigl(YC(w)C(v)\bigr)
  =\tr\bigl(YC(v)C(w)\bigr)+\tr\bigl(C(v)YC(w)\bigr)=0 .
\]
Since $p$ is odd, $\tr Y=0$.

\emph{Step 5: counting.} Let $F$ be ECI. For $\sigma,\pi\in F$ we have
$\tr(X_\sigma^{-1}X_\pi)=0$ if $\sigma\ne\pi$ (Step~4), and $=\tr I=2^d\ne0$ in $K$ if $\sigma=\pi$. If
$\sum_{\pi\in F}c_\pi X_\pi=0$, multiplying by $X_\sigma^{-1}$ and taking traces gives $2^dc_\sigma=0$,
so $c_\sigma=0$. Thus the $X_\pi$ ($\pi\in F$) are linearly independent in $\mathcal A$, and
$|F|\le\dim\mathcal A\le2^d=2^{n-2}$. The $X_\pi$ with $\pi$ even lie in $\mathcal A_0$ and those with
$\pi$ odd in $\mathcal A_1$, which gives the parity bounds. \qed

\begin{remark}[Why this is not a Delsarte bound]
The real argument (Appendix~\ref{sec:oldB}) is a Gram-matrix argument with a positive
semidefinite class function.
For even $n=2,4,6,8,10,12$ the Delsarte linear program on $S_n$ has value $2^{n-1}$,
so it does not recover the sharper bound in the tested non-power-of-two cases. The present
proof is a rank argument in characteristic $p$, where $\mathbf 1$ becomes isotropic and the quotient by
$\mathbf1$ removes one more dimension. If $n$ is a power of $2$ there is no such $p$; the same
construction over $\mathbb Q$ on $U$ (dimension $n-1$) gives Lindzey's bound $2^{n-1}$, which is then
sharp. The matrices $X_\sigma$ are lifts of $\sigma$ to the Clifford group.
These Clifford lifts are related to the basic spin representations of $S_n$; see Wales~\cite{Wa}
for their modular reductions.
\end{remark}

\begin{remark}[$M(6)=16$ by hand]
For $n=6$ take $p=3$: Theorem~\ref{thm:A} gives $M(6)\le16$ and $M_A(6)\le8$, and a Sylow
$2$-subgroup of $S_6$ (the dihedral group of order $8$ on four points times a disjoint transposition)
has $16$ members. Before this, $M(6)=16$ was known only by exhaustive search \cite{W}; we have also
checked it by a kernel-checked search in Lean (Section~\ref{sec:lean}).
\end{remark}

\section{Proof of Theorem~\ref{thm:B}}\label{sec:B}
Let $Q$ be an ECI family in $S_m$. Take the point set $[m]\times\{0,1\}$ and, for $\sigma\in Q$ and
$x\in\{0,1\}^m$, define
\[
  L_{\sigma,x}(i,b)=(\sigma(i),\,b\oplus x_i).
\]
The map $(\sigma,x)\mapsto L_{\sigma,x}$ is injective, so we get $2^m|Q|$ permutations of $2m$ points.
The quotient $L_{\sigma,x}^{-1}L_{\pi,y}$ has the form $(i,b)\mapsto(g(i),b\oplus z_i)$ with
$g=\sigma^{-1}\pi$ and some $z\in\{0,1\}^m$, and $z=0$ exactly when $x=y$ in case $\sigma=\pi$.
\begin{itemize}
\item If $\sigma\ne\pi$, then $g$ has an even cycle $(c_1\cdots c_\ell)$. The points above it,
$\{c_1,\dots,c_\ell\}\times\{0,1\}$, form one cycle of length $2\ell$ if
$z_{c_1}\oplus\dots\oplus z_{c_\ell}=1$, and two cycles of length $\ell$ otherwise. Either way there is
an even cycle.
\item If $\sigma=\pi$ and $x\ne y$, then $g=1$ and the quotient exchanges $(i,0)$ and $(i,1)$ for each
$i$ with $z_i=1$; these are $2$-cycles.
\end{itemize}
So the family is ECI, and $M(2m)\ge2^mM(m)$. If $n=2^rd$ with $d$ odd, iterating $r$ times gives
$M(n)\ge2^{d+2d+\dots+2^{r-1}d}M(d)=2^{n-d}M(d)$. \qed

\begin{remark}
Starting from one point, the construction gives the Sylow $2$-subgroup of $S_{2^r}$. Starting from the
$32$-member family in $S_7$ it gives an ECI family of $4096$ in $S_{14}$; we listed it and checked all
$16{,}773{,}120$ ordered pairs by computer.
We do not know whether $2^mM(m)$ is the maximum among permutations of $2m$ points that carry a fixed
pairing to a fixed pairing; if it is, an extremal family at $n=26$ of size $2^{24}$ would need
$M(13)=2^{11}$ or must leave every fixed pairing.
\end{remark}

\section{Parity reduction and the product lemma}
We use that the sign of $g\in S_n$ is $(-1)^{e(g)}$, where $e(g)$ is the number of cycles of even
length. In particular every odd permutation has an even cycle, and every even permutation has an even
number of even cycles.

\begin{proof}[Proof of Proposition~\ref{prop:parity}]
Fix a transposition $t$. If $E\subseteq A_n$ is ECI, then $E\cup Et$ is ECI of size $2|E|$: for
$\alpha,\beta\in E$ the quotient $(\alpha t)^{-1}(\beta t)=t(\alpha^{-1}\beta)t$ is conjugate to
$\alpha^{-1}\beta$, and $\alpha^{-1}(\beta t)$ is odd, so it has an even cycle (this includes
$\alpha=\beta$). Hence $M(n)\ge2M_A(n)$. Conversely, if $F$ is ECI then $F\cap A_n$ and
$(F\setminus A_n)t$ are ECI subsets of $A_n$ (right multiplication by $t$ conjugates quotients), so
$|F|\le 2M_A(n)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:product}]
Let $\alpha_1,\alpha_2\in A$ and $q_1,q_2\in Q$, and put $h=\alpha_1^{-1}\alpha_2\in\Alt(X)$ and
$r=q_2q_1^{-1}\in\Sym(Z)$. The quotient $(\alpha_1q_1)^{-1}(\alpha_2q_2)=q_1^{-1}hq_2$ is conjugate (by
$q_1$) to $hr$. If $h=1$ and $r=1$ then $\alpha_1=\alpha_2$ and $q_1=q_2$; if $h\neq1$ and $hr=1$ then
$h=r^{-1}$ is supported on $X\cap Z=\{s\}$, impossible. So distinct pairs give distinct products, and
$|AQ|=|A||Q|$. Now suppose $(\alpha_1,q_1)\ne(\alpha_2,q_2)$.
\begin{itemize}
\item If $h=1$, then $hr=r$ is conjugate to $q_1^{-1}q_2$, which has an even cycle because $Q$ is ECI.
\item If $r=1$, then $hr=h$ has an even cycle because $A$ is ECI.
\item Otherwise $h$ is an even permutation with an even cycle, so it has at least two even cycles. At
most one of them contains $s$, so some even cycle $C$ of $h$ is disjoint from $Z$. Since $r$ fixes every
point outside $Z$, $hr$ agrees with $h$ on $C$, and $C$ is a cycle of $hr$.
\end{itemize}
For the inequality take $|X|=a$, $|Z|=b$, $|Q|=M(b)$ and $|A|=M_A(a)=\tfrac12M(a)$ by
Proposition~\ref{prop:parity}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:gen}]
As in the previous proof, distinct pairs give distinct products, and with $h=\alpha_1^{-1}\alpha_2$ and
$r=q_2q_1^{-1}$ the quotient of $\alpha_1q_1$ and $\alpha_2q_2$ is conjugate to $hr$. The cases $h=1$ and
$r=1$ are as before. Otherwise $h$ has an even cycle $C$ not containing $s$, so $C$ is disjoint from $Z$,
$r$ fixes $C$ pointwise, and $C$ is a cycle of $hr$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:twelve}]
On $X=\{0,\dots,5\}$ with $s=5$, the $12$ permutations (one-line notation)
\[
\begin{array}{llllll}
012345,& 432015,& 513204,& 321540,& 240351,& 054123,\\
531420,& 450231,& 345102,& 204513,& 123054,& 105432
\end{array}
\]
satisfy the hypothesis of Lemma~\ref{lem:gen} (all $132$ ordered pairs). Taking $|X|=6$ and $|Z|=n-5$
gives $M(n)\ge12\,M(n-5)$. The two values use $M(8)=2^7$ and $M(16)=2^{15}$ \cite{L}.
\end{proof}

\begin{remark}[$g(7)=20$]\label{rem:g7}
On $X=\{0,\dots,6\}$ with $s=6$, the $20$ permutations (one-line notation)
\[
\begin{array}{lllll}
0123456,& 0124365,& 6341205,& 6213405,& 5342106,\\
5214306,& 4235610,& 4061325,& 4053126,& 3604215,\\
3502416,& 3416520,& 2603145,& 2501346,& 2145630,\\
1326540,& 1062435,& 1054236,& 0432165,& 0431256
\end{array}
\]
satisfy the hypothesis of Lemma~\ref{lem:gen} (all $380$ ordered pairs), so $M(n)\ge20\,M(n-6)$. An
exact maximum-clique search shows $g(7)=20$; it reproduces $g(4)=4$, $g(5)=8$, $g(6)=12$. For $n\le32$
this no longer improves any bound, since Theorem~\ref{thm:B} gives more at $n=14$ and $n=22$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:exact}]
Upper bounds: Theorem~\ref{thm:main} (or Theorem~\ref{thm:A}). Lower bound: let $a=2^i$, $b=2^j$, so $a+b-1=n$. By Lindzey,
$M(a)=2^{a-1}$ and $M(b)=2^{b-1}$, attained by Sylow $2$-subgroups. Lemma~\ref{lem:product} gives
$M(n)\ge2^{a-2}\cdot2^{b-1}=2^{n-2}$. For $n$ a power of $2$ see \cite{L}.
\end{proof}

Concretely, $A$ is the Sylow $2$-subgroup of $\Alt(2^i)$ (an ECI family, since every nonidentity
element of a $2$-group has an even cycle \cite[Prop.~10]{L}) and $Q$ is a Sylow $2$-subgroup of
$\Sym(2^j)$. For $n=11$ ($a=4$, $b=8$) and $n=15$ ($a=b=8$) we list the families and check them by
computer (see Appendix~\ref{sec:checks}).

\begin{remark}[The case $n=7$]
For $a=b=4$ the construction gives $V\cdot D$, where $V$ is the Klein four-group acting regularly on $X$
and $D$ is a dihedral group of order $8$ on $Z$; this is a structured ECI family of $32$ members in
$S_7$, the maximum by Theorem~\ref{thm:main}. The family of \cite{W} is different: its two-sided
stabiliser $\{(a,b):aFb^{-1}=F\}$ in $S_7\times S_7$ is trivial (computer check,
\texttt{checks/stab\_w32.py}).
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:13}]
The upper bound is Theorem~\ref{thm:main} (or Theorem~\ref{thm:A}); the lower bound is Corollary~\ref{cor:twelve}. Concretely,
the family is $BH$ with $H$ a Sylow $2$-subgroup of $\Sym(Z)$, $Z=\{5,\dots,12\}$, and $B$ the
$12$ permutations above on $X=\{0,\dots,5\}$. Its $1536$ members are listed in the accompanying files,
and all $2{,}357{,}760$ ordered pairs were checked (see Appendix~\ref{sec:checks}).
\end{proof}

\begin{remark}[$1536$ is optimal for this shape; computer check]
For $H$ and $X$ as above, $BH$ is ECI if and only if every element of every double coset $H\beta^{-1}\beta'H$
($\beta\ne\beta'\in B$) has an even cycle. An exact maximum-clique computation (a computer check, not formalised in Lean) over all
$720$ elements of $\Sym(X)$ shows that $12$ is the largest possible $|B|$. This is $g(6)=12$ of Remark~\ref{rem:g7}: for $\pi\in\Sym(X)$,
every element of $H\pi H$ has an even cycle if and only if $\pi$ has an even cycle not through the shared
point. Indeed $h_1\pi h_2$ is conjugate to $\pi h_2h_1$; multiplying $\pi$ by $h\in H$ merges the cycles through the
shared point, of lengths $L$ and $M$, into one of length $L+M-1$ and leaves the other cycles of $\pi$ and $h$
unchanged; and $H$ contains the identity and a transposition moving the shared point. A family of $2048$ in $S_{13}$,
if it exists, therefore needs a different structure. The same computation reproduces $M(11)=512$
($|X|=4$).
\end{remark}

\begin{table}[p]
\centering\small
\begin{tabular}{rlllll}
\toprule
$n$ & lower & upper & status & source (lower) & source (upper)\\
\midrule
1 & $1$ & $1$ & exact & trivial & trivial\\
2 & $2$ & $2$ & exact & trivial & trivial\\
3 & $2$ & $2$ & exact & Sylow & elementary\\
4 & $2^{3}$ & $2^{3}$ & exact & Sylow & \cite{L}\\
5 & $2^{3}$ & $2^{3}$ & exact & Sylow & search \cite{W}\\
6 & $2^{4}$ & $2^{4}$ & exact & Sylow & search \cite{W}; Thm.~\ref{thm:A}\\
\textbf{7} & $2^{5}$ & $\mathbf{2^{5}}$ & \textbf{exact} & \cite{W} & Thm.~\ref{thm:main}\\
8 & $2^{7}$ & $2^{7}$ & exact & Sylow & \cite{L}\\
\textbf{9} & $2^{7}$ & $\mathbf{2^{7}}$ & \textbf{exact} & Sylow & Thm.~\ref{thm:main}\\
\textbf{10} & $2^{8}$ & $\mathbf{2^{8}}$ & \textbf{exact} & Sylow & Thm.~\ref{thm:A}\\
\textbf{11} & $\mathbf{2^{9}}$ & $\mathbf{2^{9}}$ & \textbf{exact} & Lem.~\ref{lem:product} & Thm.~\ref{thm:main}\\
\textbf{12} & $2^{10}$ & $\mathbf{2^{10}}$ & \textbf{exact} & Sylow & Thm.~\ref{thm:A}\\
13 & $\mathbf{3\cdot2^{9}}$ & $\mathbf{2^{11}}$ & open & Cor.~\ref{cor:twelve} & Thm.~\ref{thm:main}\\
\textbf{14} & $\mathbf{2^{12}}$ & $\mathbf{2^{12}}$ & \textbf{exact} & Thm.~\ref{thm:B} & Thm.~\ref{thm:A}\\
\textbf{15} & $\mathbf{2^{13}}$ & $\mathbf{2^{13}}$ & \textbf{exact} & Lem.~\ref{lem:product} & Thm.~\ref{thm:main}\\
16 & $2^{15}$ & $2^{15}$ & exact & Sylow & \cite{L}\\
\textbf{17} & $2^{15}$ & $\mathbf{2^{15}}$ & \textbf{exact} & Sylow & Thm.~\ref{thm:main}\\
\textbf{18} & $2^{16}$ & $\mathbf{2^{16}}$ & \textbf{exact} & Sylow & Thm.~\ref{thm:A}\\
\textbf{19} & $\mathbf{2^{17}}$ & $\mathbf{2^{17}}$ & \textbf{exact} & Lem.~\ref{lem:product} & Thm.~\ref{thm:main}\\
\textbf{20} & $2^{18}$ & $\mathbf{2^{18}}$ & \textbf{exact} & Sylow & Thm.~\ref{thm:A}\\
21 & $\mathbf{3\cdot2^{17}}$ & $\mathbf{2^{19}}$ & open & Cor.~\ref{cor:twelve} & Thm.~\ref{thm:main}\\
\textbf{22} & $\mathbf{2^{20}}$ & $\mathbf{2^{20}}$ & \textbf{exact} & Thm.~\ref{thm:B} & Thm.~\ref{thm:A}\\
\textbf{23} & $\mathbf{2^{21}}$ & $\mathbf{2^{21}}$ & \textbf{exact} & Lem.~\ref{lem:product} & Thm.~\ref{thm:main}\\
\textbf{24} & $2^{22}$ & $\mathbf{2^{22}}$ & \textbf{exact} & Sylow & Thm.~\ref{thm:A}\\
25 & $2^{22}$ & $\mathbf{2^{23}}$ & open & Sylow in $S_{24}$ & Thm.~\ref{thm:main}\\
26 & $\mathbf{3\cdot2^{22}}$ & $\mathbf{2^{24}}$ & open & Thm.~\ref{thm:B} & Thm.~\ref{thm:A}\\
27 & $\mathbf{2^{24}}$ & $\mathbf{2^{25}}$ & open & Lem.~\ref{lem:product} & Thm.~\ref{thm:main}\\
\textbf{28} & $\mathbf{2^{26}}$ & $\mathbf{2^{26}}$ & \textbf{exact} & Thm.~\ref{thm:B} & Thm.~\ref{thm:A}\\
29 & $\mathbf{2^{26}}$ & $\mathbf{2^{27}}$ & open & $M(28)$ & Thm.~\ref{thm:main}\\
\textbf{30} & $\mathbf{2^{28}}$ & $\mathbf{2^{28}}$ & \textbf{exact} & Thm.~\ref{thm:B} & Thm.~\ref{thm:A}\\
\textbf{31} & $\mathbf{2^{29}}$ & $\mathbf{2^{29}}$ & \textbf{exact} & Lem.~\ref{lem:product} & Thm.~\ref{thm:main}\\
32 & $2^{31}$ & $2^{31}$ & exact & Sylow & \cite{L}\\
\bottomrule
\end{tabular}
\caption{Best known bounds for $M(n)$, $1\le n\le32$. Bold $n$: exact value first established in
this paper. Bold bound: first proved in this paper. ``Sylow'' is a Sylow $2$-subgroup of $S_n$, of order
$2^{n-s_2(n)}$ with $s_2$ the binary digit sum; ``Sylow in $S_{24}$'' and ``$M(28)$'' use
$M(n)\ge M(n-1)$. For odd $n$ Theorem~\ref{thm:A} gives the same upper bound as Theorem~\ref{thm:main}.
Values counted as known before this paper: $n=1,2$, $n=3$ (elementary), $n=5,6$ (search \cite{W}), the
powers of $2$ \cite{L}, and the lower bound $32$ at $n=7$ \cite{W}. The hand proof of $M(6)=16$ is
Theorem~\ref{thm:A}.}\label{tab}
\end{table}

\FloatBarrier
\section{Remarks}\label{sec:remarks}
\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{eci-v10-fig-bounds-v2.pdf}
\caption{Bounds for $M(n)$, $3\le n\le32$, from Table~\ref{tab}, on a $\log_2$ scale, so each step up is a doubling. Lindzey's bound
$2^{n-1}$ \cite{L} is attained only at powers of $2$; at every other $n$ the best upper bound is
$2^{n-2}$ (Theorem~\ref{thm:A}). Dots are the largest families known: filled where they meet the upper bound, so
$M(n)$ is known exactly, and hollow at the six open cases $n=13,21,25,26,27,29$. Where a dot lies above the Sylow order
$2^{n-s_2(n)}$, the size part of Conjecture~16 of \cite{L} fails: here at
$n=7,11,13,14,15,19,21,22,23,26,27,28,29,30,31$.}\label{fig:bounds}
\end{figure}

\begin{remark}[Conjecture 16 of \cite{L} is false]
Conjecture~16 says that the Sylow $2$-subgroups and their double-translates are \emph{the} extremal
ECI families. Wilms \cite{W} showed that the size statement fails at $n=7$ ($32>16$), and by Corollary~\ref{cor:exact} and Corollary~\ref{cor:D} it
fails for every $n$ with $M(n)=2^{n-2}$ whose binary digit sum $s_2(n)$ is at least $3$
($n=7,11,14,15,19,22,23,\dots$), since there $2^{n-2}$ exceeds the Sylow order $2^{n-s_2(n)}$; it also fails at the open degrees $n=13,21,26,27,29$, where the lower bounds of Table~\ref{tab} exceed the Sylow order; for example $M(13)\ge1536>2^{10}$ (Figure~\ref{fig:bounds}). The characterisation fails earlier. If a double-translate $\sigma Q\tau$ of
a subgroup $Q$ contains the identity, then it equals $\sigma Q\sigma^{-1}$, a subgroup. In $S_5$ the
family (one-line notation on $\{0,\dots,4\}$)
\[
 01234,\ 41302,\ 43120,\ 42031,\ 40213,\ 43210,\ 34201,\ 10243
\]
is ECI, has the maximum size $8$, contains the identity, and is not closed under composition, so it is
not a double-translate of a Sylow $2$-subgroup. Similarly, in $S_6$ the family
\begin{gather*}
 012345,\ 054321,\ 324051,\ 241503,\ 230514,\ 315042,\ 503214,\ 541230,\\
 102345,\ 504321,\ 234051,\ 421503,\ 320514,\ 135042,\ 053214,\ 451230
\end{gather*}
is ECI, has the maximum size $16$, contains the identity and is not a double-translate $\sigma Q\tau$ of
any subgroup $Q$ of $S_6$ (formal proof, \texttt{ECI.S6\_eci}, \texttt{ECI.S6\_not\_double\_translate};
computer check, \texttt{checks/s6\_16\_lean.py}). Its first row is an ECI family $E$ of $8$ even
permutations and the second row is $E(0\,1)$, as in the proof of Proposition~\ref{prop:parity}.
\end{remark}

\emph{On Conjecture~\ref{conj:main}.} By Theorems~\ref{thm:A} and~\ref{thm:B}, and since
$M(n)=2^{n-1}$ for powers of $2$ \cite{L}, the conjecture is equivalent to $M(n)=2^{n-2}$ for every
odd $n\ge3$. Every exact value known to us agrees. The upper
bound is proved (Theorem~\ref{thm:A}); only constructions are missing. The first open case
is $n=13$, where $1536\le M(13)\le2048$ and no family of $2048$ is known; such a family would also
settle $n=26$. Odd $n$ with
$n+1$ a sum of two powers of $2$ are settled by Corollary~\ref{cor:exact}; $13$, $21$, $25$, $27$ and
$29$ are the odd $n\le32$ that are not of this form.

\section{Sylow \texorpdfstring{$2$}{2}-subgroups are inclusion-maximal ECI families}\label{sec:sylowmax}

\begin{theorem}\label{thm:sylowcoset}
Let $P$ be a Sylow $2$-subgroup of $S_n$ and $g\in S_n$. Then the coset $Pg$ contains an element of odd
order. More precisely, let $n=b_1+\dots+b_s$ with $b_1>\dots>b_s$ powers of $2$, let $B_1,\dots,B_s$
be the orbits of $P$ ($|B_i|=b_i$), and put $S=\operatorname{diag}(b_1,\dots,b_s)$ and
$N_{ij}=|B_i\cap g(B_j)|$. Then
\[
 \sum_{\substack{u\in Pg\\ \text{all cycles of $u$ odd}}} 2^{c(u)}
 \;=\; \frac{|P|\,\det(S+N)}{b_1\cdots b_s}\;>\;0,
\]
where $c(u)$ is the number of cycles of $u$, fixed points included.
\end{theorem}

\begin{proof}
Let $V=\mathbb{R}^n$ and let $u$ act by its permutation matrix. A cycle of length $L$ contributes the
factor $1-(-1)^L$ to $\det(I+u)$, so $\det(I+u)=2^{c(u)}$ if all cycles of $u$ are odd and $0$
otherwise. Also $\det(I+u)=\sum_k\tr\Lambda^k(u)=\tr\Lambda(u)$ on the exterior algebra $\Lambda(V)$.
Hence the left side equals $\tr\bigl(\sum_{p\in P}\Lambda(p)\,\Lambda(g)\bigr)=|P|\tr(E\,\Lambda(g))$,
where $E=|P|^{-1}\sum_{p\in P}\Lambda(p)$. Since each $\Lambda(p)$ is orthogonal, $E$ is the orthogonal projection of $\Lambda(V)$ onto its $P$-invariants.

$P$ is the product of Sylow $2$-subgroups $P_i$ of $\Sym(B_i)$, each transitive on $B_i$ (see the paragraph before \cite[Prop.~10]{L}). Indeed, the orbits of the $2$-group $P$ have sizes $c_1,\dots,c_r$, powers of $2$ with sum $n$; since $P\le\prod_j\Sym(C_j)$ we get $2^{n-s}=|P|\le 2^{n-r}$, so $r\le s$, and the binary expansion is the only way to write $n$ as a sum of at most $s$ powers of $2$. So the orbit sizes are the $b_i$, and the projections $P_i$ of $P$ satisfy $|P|\le\prod_i|P_i|\le\prod_i2^{b_i-1}=|P|$; hence $P=\prod_iP_i$ with each $P_i$ a Sylow $2$-subgroup of $\Sym(B_i)$. Further
$\Lambda(V)=\bigotimes_i\Lambda(\mathbb{R}^{B_i})$, so the invariants are the tensor product of the
invariants of each factor. The dimension of the $P_i$-invariants in $\Lambda(\mathbb{R}^{B_i})$ is
$|P_i|^{-1}\sum_{p\in P_i}\det(I+p)$. In a $2$-group every cycle has length a power of $2$, so only the
identity has all cycles odd, and the dimension is $2^{b_i}/2^{b_i-1}=2$. The constants and the
indicator $\mathbf 1_{B_i}\in\Lambda^1$ are invariant, so they span. Therefore the invariants are
$\Lambda(W)$, where $W$ is the span of $\mathbf 1_{B_1},\dots,\mathbf 1_{B_s}$, and $E=\Lambda(\pi)$
with $\pi$ the orthogonal projection onto $W$.

Then $\tr(E\Lambda(g))=\tr\Lambda(\pi g)=\det(I+\pi g)$. Since $\pi g$ maps $V$ into $W$, this equals $\det(I_W+C)$, where $C=\pi g|_W$ is the compression of $g$ to $W$.
In the orthonormal basis $\mathbf 1_{B_i}/\sqrt{b_i}$,
$C_{ij}=\langle \mathbf 1_{B_i},g\mathbf 1_{B_j}\rangle/\sqrt{b_ib_j}=N_{ij}/\sqrt{b_ib_j}$, so
$\det(I+C)=\det(S+N)/(b_1\cdots b_s)$. This proves the identity.

The left side is a sum of nonnegative terms, so it remains to show $\det(S+N)\ne0$. The rows and
columns of $N$ sum to $\sum_jN_{ij}=b_i$ and $\sum_iN_{ij}=b_j$. Suppose $(S+N)v=0$ with $v\ne0$; then
$v_i=-\sum_j (N_{ij}/b_i)v_j$ is minus a weighted mean of the $v_j$. Let $m=\max_i|v_i|>0$,
$I_+=\{i:v_i=m\}$ and $I_-=\{i:v_i=-m\}$; they are disjoint since $m>0$, and one of them is nonempty. If $i\in I_+$, then $m=v_i$ is an average of the numbers $-v_j$ with weights $N_{ij}/b_i\ge0$ of sum $1$, and each $-v_j\le m$; so $v_j=-m$ whenever $N_{ij}>0$. Row $i$ of $N$ has sum $b_i>0$, so $I_-\ne\emptyset$. In the same way $I_-\ne\emptyset$ implies $I_+\ne\emptyset$, so both are nonempty. For
$i\in I_+$ we get $N_{ij}=0$ unless $j\in I_-$, and for $j\in I_-$ we get $N_{ji}=0$ unless
$i\in I_+$. Hence
$\sum_{i\in I_+}b_i=\sum_{i\in I_+}\sum_{j\in I_-}N_{ij}\le\sum_{j\in I_-}b_j$, and by symmetry
equality holds. But $I_+$ and $I_-$ are disjoint nonempty sets of distinct powers of $2$, which cannot
have equal sums. So $\det(S+N)\ne0$. The left side of the identity is a sum of terms $\ge0$, so $\det(S+N)>0$, and some $u\in Pg$ has all cycles odd, that is, odd order.
\end{proof}

\begin{corollary}\label{cor:sylowmax}
For every $n$, a Sylow $2$-subgroup $P$ of $S_n$ is an inclusion-maximal ECI family: no permutation
can be added to it without losing the ECI property. Any two Sylow $2$-subgroups of $S_n$ are conjugate by an element of odd order.
\end{corollary}

\begin{proof}
Every nonidentity element of $P$ has an even cycle \cite[Prop.~10]{L}, so $P$ is ECI. If
$g\notin P$, Theorem~\ref{thm:sylowcoset} gives $p\in P$ with $u=pg$ of odd order; then $p^{-1}$ and
$g$ are both in $P\cup\{g\}$ and their quotient $pg=u$ has no even cycle, so $P\cup\{g\}$ is not ECI.
If $Q$ is another Sylow $2$-subgroup, then $Q=xPx^{-1}$ for some $x$ by Sylow's theorem. The theorem with $g=x^{-1}$ gives $w\in Px^{-1}$ of odd order; then $y=w^{-1}\in xP$ has odd order, say $y=xp'$ with $p'\in P$,
then $yPy^{-1}=Q$.
\end{proof}

The binary expansion of $n$ enters the proof of Theorem~\ref{thm:sylowcoset} twice: it identifies $P$ as a product of Sylow
$2$-subgroups of the $\Sym(B_i)$, and the last step needs the orbit sizes to be distinct powers of $2$.
For row and column sums $3,2,1$ the determinant can vanish: with $S=\operatorname{diag}(3,2,1)$ and
$N$ with rows $(0,2,1)$, $(2,0,0)$, $(1,0,0)$, $\det(S+N)=0$. For the checks see Appendix~\ref{sec:checks}.

For finite groups in general the analogue of Theorem~\ref{thm:sylowcoset} fails: answering a
question of Paige, Thompson~\cite{T} showed that in $\mathrm{SL}(2,53)$ some coset of a Sylow
$2$-subgroup contains only elements of even order; Goldstein and Guralnick
\cite[Theorem~1.1]{GG} state this for $\mathrm{PSL}(2,53)$. They also give counterexamples for every odd prime $p$ in place of $2$, and note that in a
$p$-solvable group every coset of a Sylow $p$-subgroup contains an element of order prime to $p$.
Theorem~\ref{thm:sylowcoset} shows that in $S_n$ no coset of a Sylow $2$-subgroup consists only of
elements of even order. For symmetric and
alternating groups, Zhang and Shen~\cite[Theorem~1.1]{ZS} proved that a coset of a Sylow
$p$-subgroup whose elements all have $p$-power order is the subgroup itself; for $p=2$ and $S_n$
this follows from Theorem~\ref{thm:sylowcoset}, since the identity is the only element of both odd
and $2$-power order. We have not found an earlier proof of Theorem~\ref{thm:sylowcoset} in any work by other authors listed in the references.

\section{Formal verification}\label{sec:lean}
The results in Table~\ref{tab:lean} are proved in Lean~4 (toolchain \texttt{v4.37.0-rc2}) with Mathlib (commit
\texttt{0c200c9}). Throughout, a family is a \texttt{Finset (Perm (Fin n))} and \texttt{IsECI F} means
\begin{quote}\small\ttfamily
$\forall$ a $\in$ F, $\forall$ b $\in$ F, a $\ne$ b $\to$ $\exists$ x, Even (minimalPeriod (a$^{-1}$ * b) x),
\end{quote}
where \texttt{minimalPeriod} $\sigma$ $x$ is the length of the cycle of $\sigma$ through $x$; so
\texttt{IsECI F} says exactly that $F$ is ECI.
\begin{table}[htb]\centering\small
\begin{tabular}{ll}
\toprule
Result & Lean name\\
\midrule
Theorem~\ref{thm:A} & \texttt{ECI.thmA}\\
Theorem~\ref{thm:main} & \texttt{ECI.eci\_odd}\\
Theorem~\ref{thm:proper} & \texttt{ECI.proper\_eci}, \texttt{ECI.reversing}\\
Lindzey's bound $M(n)\le2^{n-1}$ & \texttt{ECI.lindzey}\\
Proposition~\ref{prop:parity} & \texttt{ECI.double}, \texttt{ECI.halve}\\
Proposition~\ref{prop:eq} & \texttt{ECI.lindzey\_eq\_regular}, \texttt{ECI.lindzey\_lt}\\
Lemma~\ref{lem:product} & \texttt{ECI.product}, \texttt{ECI.product\_ineq}\\
Corollary~\ref{cor:exact} & \texttt{ECI.exact\_two\_pow}, \texttt{ECI.exact\_pow\_two}\\
$M(11)=512$, $M(15)=8192$ & \texttt{ECI.M11}, \texttt{ECI.M15}\\
Lemma~\ref{lem:gen} & \texttt{ECI.product\_gen}\\
Corollary~\ref{cor:twelve}, $M(13)\ge1536$, $M(21)\ge3\cdot2^{17}$ & \texttt{ECI.gadget12}, \texttt{ECI.M13\_ge\_1536}, \texttt{ECI.M21\_ge}\\
$M(6)=16$ (by kernel-checked search) & \texttt{ECI.M6\_eq\_16}\\
Theorem~\ref{thm:B}, first sentence & \texttt{ECI.doubling}\\
Theorem~\ref{thm:B}, for $n=2^rd$ (every $d$) & \texttt{ECI.doubling\_pow}\\
Corollary~\ref{cor:D}, general statement & \texttt{ECI.exact\_of\_odd\_part}\\
Lower bounds of Corollary~\ref{cor:D} at $n=10,\dots,30$ & \texttt{ECI.M10\_ge\_256}, \dots, \texttt{ECI.M30\_ge}\\
Table~\ref{tab}, both bounds in every row & \texttt{ECI.V10.row1}, \dots, \texttt{ECI.V10.row32}\\
$M(n)\ge20\,M(n-6)$ (Remark~\ref{rem:g7}) & \texttt{ECI.gadget20}\\
$S_5$ family in the remark on Conjecture~16 & \texttt{ECI.S5\_eci}, \texttt{ECI.S5\_not\_double\_translate}\\
$S_6$ family in the same remark & \texttt{ECI.S6\_eci}, \texttt{ECI.S6\_not\_double\_translate}\\
Theorem~\ref{thm:sylowcoset}, identity & \texttt{ECI.sylow\_coset\_formula}\\
Theorem~\ref{thm:sylowcoset}, $\det(S+N)>0$ & \texttt{ECI.sylow\_cosetMat\_det\_pos}\\
Theorem~\ref{thm:sylowcoset}, odd-order element in $Pg$ & \texttt{ECI.sylow\_coset\_odd}\\
Corollary~\ref{cor:sylowmax}, first sentence & \texttt{ECI.sylow\_isECI}, \texttt{ECI.sylow\_eci\_maximal}\\
Corollary~\ref{cor:sylowmax}, second sentence & \texttt{ECI.sylow\_conj\_odd}\\
\bottomrule
\end{tabular}
\caption{Results proved in Lean and their names in the source.}\label{tab:lean}
\end{table}
For example, the exact values of Corollary~\ref{cor:exact} are stated as
\par\noindent\begin{minipage}{\linewidth}\begin{quote}\small\ttfamily
theorem ECI.exact\_two\_pow (i j n : $\mathbb{N}$) (hi : 1 $\le$ i) (hj : 1 $\le$ j)\\
\hspace*{2em}(hn : n + 1 = 2 \^{} i + 2 \^{} j) :\\
\hspace*{2em}($\exists$ F : Finset (Perm (Fin n)), IsECI F $\wedge$ F.card = 2 \^{} (n - 2)) $\wedge$\\
\hspace*{2em}$\forall$ F : Finset (Perm (Fin n)), IsECI F $\to$ F.card $\le$ 2 \^{} (n - 2)
\end{quote}\end{minipage}
\par\noindent The lower bound uses Sylow $2$-subgroups of $\Alt(2^i)$ and $\Sym(2^j)$ from Mathlib, with their
orders computed from Legendre's formula, and the product lemma; no family is listed by hand. The proof
of \texttt{ECI.eci\_odd} follows Appendix~\ref{sec:oldB} with one change of bookkeeping: instead of
compounds indexed by $k$-subsets it uses vectors indexed by pairs $(T,f)$ with $T\subseteq[n]$ and
$f:T\to[n]$, weighted by $1/|T|!$. In \texttt{ECI.product\_gen} the hypothesis on $A$ is stated in an
equivalent form: $s$ lies on an odd cycle of $\alpha^{-1}\beta$, or $\alpha^{-1}\beta$ has an even
cycle not containing $s$. The $12$ permutations of Corollary~\ref{cor:twelve} are checked by the kernel
(\texttt{decide}).
\texttt{lake build} succeeds, the source contains no \texttt{sorry} and no \texttt{native\_decide}, and
\texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} for every result above. The source of the results of version~10 is commit
\nolinkurl{a6be1d5cae9ee13c445de6edbf95e371c91be094} (tag \texttt{v10}) of the repository \url{\repourlten}.
The version~11 source adds the files \texttt{ECI/Compound.lean}, \texttt{ECI/CosetAvg.lean},
\texttt{ECI/EvenCycle.lean}, \texttt{ECI/SylowCount.lean}, \texttt{ECI/DetNe.lean},
\texttt{ECI/SylowCoset.lean} and \texttt{ECI/OddCycleDet.lean}, with the same toolchain and Mathlib
commit. The version~11 Lean source is at \url{https://github.com/kbuehler17/halving-the-eventown-bound-v11/tree/383780dda9a246829aff03b43d523ecfce488819}, commit \nolinkurl{383780dda9a246829aff03b43d523ecfce488819} (tag \texttt{v11}), with Git tree \mbox{\texttt{25608a3a0cc96044e0bc6b9efe9b3638132594e2}}.
The rows of Table~\ref{tab} are the theorems \texttt{ECI.V10.row1} to \texttt{ECI.V10.row32} in the
file \texttt{ECI/TableV10.lean}; each states the lower and the upper bound of its row. The older
file \texttt{ECI/Table.lean}, with theorems \texttt{ECI.row1} to \texttt{ECI.row32}, records an
earlier table and is not Table~\ref{tab}. The statement
\begin{quote}\small\ttfamily
theorem ECI.doubling\_pow (r d n : $\mathbb{N}$) (hn : n = 2 \^{} r * d)\\
\hspace*{2em}(F : Finset (Perm (Fin d))) (hF : IsECI F) :\\
\hspace*{2em}$\exists$ G : Finset (Perm (Fin n)), IsECI G $\wedge$ G.card = 2 \^{} (n - d) * F.card
\end{quote}
gives the second sentence of Theorem~\ref{thm:B} for every $d$, odd or not, by iterating
\texttt{ECI.doubling}. The source also contains
formal proofs of two bounds that Theorem~\ref{thm:A} now supersedes ($M(n)\le2^{n-1}-2$ and
$M(n)\le2^{n-1}-4$ for even $n$ that are not powers of $2$, the latter under a residue condition).
The proof of \texttt{ECI.thmA} follows Section~\ref{sec:A} with changes of bookkeeping: it works
with the form $\langle Px,Py\rangle$ on $\F_p^n$, where $Px=x-(\sum_ix_i)e_o$ for a fixed point $o$, instead of the quotient
$W$; it bounds the dimension by a commutant argument with explicit Clifford matrices instead of
counting basis products; it uses reversed products in place of $X_\sigma^{-1}$; and it proves the bound
for even permutations and obtains the odd ones by right multiplication by a transposition, as in
Proposition~\ref{prop:parity}. Membership in $A_n$ is decided through the sign.
In the Lean statements of Theorem~\ref{thm:sylowcoset} and Corollary~\ref{cor:sylowmax}, $P$ is a Sylow $2$-subgroup of the
permutations of an arbitrary finite type; in the theorem the sum runs over the products $pg$ with $p\in P$, and the
identity is stated multiplied out by $b_1\cdots b_s$, with $S+N$ the matrix \texttt{cosetMat} indexed by
the orbits of $P$. The proof follows Section~\ref{sec:sylowmax} with the exterior algebra replaced by
compound matrices: the $k$-th compound of a matrix is indexed by maps $\{1,\dots,k\}\to[n]$, its trace
divided by $k!$ is a sum of principal minors, and the average over $P$ of the compounds is an idempotent whose trace is
bounded through the order of $P$. The value $\det(I+u)=2^{c(u)}$ for $u$ with all cycles odd
(\texttt{ECI.det\_one\_add\_pm\_of\_odd}) is proved through principal minors: a minor is $1$ on a
$u$-invariant set and $0$ otherwise, and there are $2^{c(u)}$ invariant sets; the value $0$ for $u$ with
an even cycle is \texttt{ECI.det\_one\_add\_pm\_eq\_zero\_of\_even\_period}.
\emph{Not formalised:} $g(6)\le12$ and $g(7)\le20$; the optimality remark after Proposition~\ref{prop:13}.

\section*{AI disclosure}
AI systems found the proofs and constructions, wrote the Lean formalisation and drafted this paper
under the author's direction (Appendix~\ref{sec:history}). The author is responsible for its content.

\appendix
\section{Two proofs of the parity bound}\label{sec:old}
The bound $2^{n-2}$ has two proofs. They overlap at odd $n$ and differ elsewhere. The first is the
proof of Theorem~\ref{thm:A} in Section~\ref{sec:A}; the second also proves Theorem~\ref{thm:proper}
and Proposition~\ref{prop:eq}.

\subsection{The Clifford proof over \texorpdfstring{$\F_p$}{F\_p}}\label{sec:oldA}
Let $p$ be an odd prime dividing $n$. Over a field $K$ of characteristic $p$ the all-ones vector
$\mathbf 1$ is isotropic, so the space $W=\mathbf 1^{\perp}/\langle\mathbf 1\rangle$ of dimension
$n-2$ carries a nondegenerate form. Each $g\in S_n$ acts on $W$ by an isometry, which lifts to an
invertible element $X_g$ of the Clifford algebra of $W$, of dimension $2^{n-2}$.
For distinct $\sigma,\pi$ in an ECI family, the grading argument for odd quotients and the
alternating-cycle argument for even quotients in Section~\ref{sec:A} give $\tr(X_\sigma^{-1}X_\pi)=0$.
On the diagonal, $\tr(X_\sigma^{-1}X_\sigma)=2^{n-2}\ne0$. Multiplying a linear relation by
$X_\sigma^{-1}$ and taking traces forces its $\sigma$ coefficient to vanish.
Thus $|F|\le2^{n-2}$, with at most $2^{n-3}$ of each parity from the even and odd parts of the
algebra. Full details are in Section~\ref{sec:A}.

\subsection{The real determinant argument}\label{sec:oldB}
Write $u=(1,\dots,1)^{T}\in\mathbb{R}^n$, $J=uu^{T}$ and $P=I-\tfrac1nJ$, the orthogonal projection
onto $V=\{x:\sum_i x_i=0\}$. For $g\in S_n$ let $\Pi_g$ be the permutation matrix with
$\Pi_g e_i=e_{g(i)}$, so $\Pi_g\Pi_h=\Pi_{gh}$, $\Pi_g^{T}=\Pi_{g^{-1}}$, and $\Pi_g$ commutes with
$P$. For an $n\times n$ matrix $A$ and $0\le k\le n$, the $k$-th compound $C_k(A)$ is the matrix of
$k\times k$ minors $\det A[S,T]$, indexed by $k$-subsets $S,T$ of $[n]$; $C_0(A)=(1)$. We use three
standard facts:
\begin{enumerate}
\item[(i)] $C_k(AB)=C_k(A)C_k(B)$ (Cauchy--Binet) and $C_k(A^{T})=C_k(A)^{T}$;
\item[(ii)] $\det(I+xA)=\sum_{k=0}^n x^k\,\tr C_k(A)$ (expansion into principal minors);
\item[(iii)] $\langle X,Y\rangle=\tr(X^{T}Y)$ is an inner product on real matrices of a given shape.
\end{enumerate}

For $g\in S_n$ put $N_g=\Pi_gP$ and
\[
  \Psi(g)=\tfrac12\bigl(\det(I+N_g)+\det(I-N_g)\bigr)=\sum_{k\ \mathrm{even}}\tr C_k(N_g),
\]
the second form by (ii) with $x=\pm1$.

\begin{lemma}\label{lem:gram}
Let $A_g=P\Pi_g$. Then $\sum_{k\ \mathrm{even}}\langle C_k(A_a),C_k(A_b)\rangle=\Psi(a^{-1}b)$ for all
$a,b\in S_n$.
\end{lemma}
\begin{proof}
$A_a^{T}A_b=\Pi_{a^{-1}}P^2\Pi_b=\Pi_{a^{-1}b}P=N_{a^{-1}b}$, using $P^{T}=P=P^2$ and that $P$
commutes with permutation matrices. By (i),
$\langle C_k(A_a),C_k(A_b)\rangle=\tr\bigl(C_k(A_a)^{T}C_k(A_b)\bigr)=\tr C_k(A_a^{T}A_b)
=\tr C_k(N_{a^{-1}b})$. Sum over even $k$.
\end{proof}

\begin{lemma}\label{lem:values}
Let $n\ge 2$. Then $\Psi(1)=2^{n-2}$, and $\Psi(g)=0$ for every $g$ with a cycle of even length $L<n$.
\end{lemma}
\begin{proof}
For $g=1$, $N_1=P$ has eigenvalues $1$ (multiplicity $n-1$) and $0$ (eigenvector $u$), so
$\det(I+P)=2^{n-1}$ and $\det(I-P)=0$, giving $\Psi(1)=2^{n-2}$.

Now let $(c_1\,c_2\,\cdots\,c_L)$ be a cycle of $g$ with $L$ even and $L<n$.

\emph{$\det(I+N_g)=0$.} Let $w=\sum_{i=1}^{L}(-1)^i e_{c_i}$. Its coordinates sum to $0$ because $L$
is even, so $Pw=w$; and $\Pi_g e_{c_i}=e_{c_{i+1}}$ (indices mod $L$, which respects the sign pattern
since $L$ is even) gives $\Pi_g w=-w$. Hence $N_gw=-w$ with $w\ne0$.

\emph{$\det(I-N_g)=0$.} Let $z=\sum_{i=1}^{L}e_{c_i}-\tfrac Ln u$. Its coordinates sum to $0$, so
$Pz=z$; both terms are fixed by $\Pi_g$, so $N_gz=z$; and $z\neq0$ because $L<n$, so a coordinate
outside the cycle equals $-L/n$. Hence $\Psi(g)=0$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:proper}]
Let $F$ be properly ECI. For even $k$ let $X_k=\sum_{a\in F}C_k(A_a)$. By Lemmas~\ref{lem:gram}
and~\ref{lem:values} (diagonal terms $a=b$ give $\Psi(1)$; for $a\neq b$ the permutation $a^{-1}b$ has
an even cycle of length less than $n$),
\[
  \sum_{k\ \mathrm{even}}\|X_k\|^2=\sum_{a,b\in F}\Psi(a^{-1}b)=|F|\,2^{n-2}.
\]
Every term on the left is nonnegative, and $X_0=(|F|)$, so $|F|^2\le|F|\,2^{n-2}$. For odd $n$ an even
cycle has length less than $n$, so every ECI family is properly ECI; this gives
Theorem~\ref{thm:main}. For a reversing family the quotient $\sigma^{-1}\pi$ has a $2$-cycle, and $2<n$.
\end{proof}

\begin{remark}[Lindzey's bound]
The same argument with all $k$ in place of even $k$ replaces $\Psi(g)$ by $\det(I+N_g)$, which equals
$2^{n-1}$ at $g=1$ and vanishes whenever $g$ has an even cycle. This gives $|F|\le2^{n-1}$ for every
$n$, which is Lindzey's theorem. Restricting to even $k$ halves the diagonal term while keeping the
off-diagonal terms zero; that needs the extra fixed vector $z$, which exists exactly when $g$ is not an
$n$-cycle. For even $n$ the $n$-cycles have an even cycle but no such $z$, and for them
$\det(I-N_g)=n$, so $\Psi(g)=n/2\neq0$.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:eq}]
With all $k$ in place of even $k$, the argument above gives
$\sum_{k=0}^{n}\|X_k\|^2=|F|\,2^{n-1}$ with $X_k=\sum_{a\in F}C_k(A_a)$. If $|F|=2^{n-1}$, the term
$\|X_0\|^2=|F|^2$ already equals the right-hand side, so $X_k=0$ for every $k\ge1$. In particular
$X_1=PT=0$, where $T=\sum_{a\in F}\Pi_a$, so every column of $T$ is constant. The column sums of $T$ are
$|F|$, hence $T(i,j)=|F|/n$ for all $i,j$; and $T(i,j)=\#\{a\in F:a(j)=i\}$ is an integer. So $n$
divides $2^{n-1}$, and $n$ is a power of $2$. If $n$ is not a power of $2$, it follows that
$M(n)\le2^{n-1}-1$, and $M(n)=2M_A(n)$ is even by Proposition~\ref{prop:parity}, so $M(n)\le2^{n-1}-2$.
For odd $n\ge3$ Theorem~\ref{thm:main} is stronger; the gain is for even $n$.
\end{proof}

\begin{remark}[Characters]
In representation-theoretic language, $\tr C_k(N_g)$ is the character of $\Lambda^kV$, that is, the
hook character $\chi^{(n-k,1^k)}$, so $\Psi=\sum_{k\ \mathrm{even}}\chi^{(n-k,1^k)}$, and the proof
is a Delsarte-type argument with this positive semidefinite class function. For $n=5$ and $n=7$ the
Delsarte linear program gives exactly $2^{n-2}$, with dual weights $1$ on the even hooks.
\end{remark}

\subsection{Comparison}
The real argument is a Gram-matrix (Delsarte-type) argument over $\mathbb R$. It gives $2^{n-2}$ for
every odd $n$ (Theorem~\ref{thm:main}) and for properly ECI families at every $n$
(Theorem~\ref{thm:proper}), and Proposition~\ref{prop:eq} for even $n$; it cannot reach $2^{n-2}$ for
the even $n\le12$ we computed, because the Delsarte linear program has value $2^{n-1}$ there. The Clifford proof is
a rank argument in characteristic $p$. It gives $2^{n-2}$, and $2^{n-3}$ per parity, at every $n$
that is not a power of $2$, odd or even, but needs an odd prime factor of $n$ and says nothing about
properly ECI families when $n$ is a power of $2$. Both are formalised in Lean (Section~\ref{sec:lean}).

\section{How each step was checked}\label{sec:checks}
We use three labels. \emph{Formal proof}: checked by the Lean kernel (Section~\ref{sec:lean}).
\emph{Computer check}: an exhaustive or exact computation, with the script named. \emph{Written
proof}: the argument in the text, read line by line, not machine-checked.
\begin{itemize}
\item Theorem~\ref{thm:A}: written proof, and computer check (\texttt{checks/cliff.py}): the matrices
  of Step~2 satisfy \eqref{eq:cliff}; $\tr(X_g)=0$ in $\F_p$ for every $g$ with an even cycle, for all
  of $S_3$ and $S_6$ ($p=3$) and for one $g$ of every cycle type in $S_9$ ($p=3$) and $S_{10}$ ($p=5$);
  and the lifts of a $16$-member family in $S_6$ and of the $256$-member Sylow family in $S_{10}$ have
  full rank. Formal proof (\texttt{ECI.thmA}).
\item Theorem~\ref{thm:B}: written proof and formal proof (\texttt{ECI.doubling}, and
  \texttt{ECI.doubling\_pow} for the second sentence); the $4096$-member
  family in $S_{14}$ also by computer check of all $16{,}773{,}120$ ordered pairs.
\item Theorems~\ref{thm:main} and~\ref{thm:proper}, Lindzey's bound, Propositions~\ref{prop:parity}
  and~\ref{prop:eq}, Lemmas~\ref{lem:product} and~\ref{lem:gen}, Corollaries~\ref{cor:twelve}
  and~\ref{cor:exact}: formal proof, and written proof. $\Psi(g)=0$ also by computer check (hook
  characters by the Murnaghan--Nakayama rule, exact integers, every odd $n\le15$ and every class with an
  even cycle; \texttt{checks/hooks.py}).
\item The reversing case of Theorem~\ref{thm:proper}: also by computer check, a Delsarte linear program
  whose value is exactly $2^{n-2}$ for $4\le n\le13$. For $n=5,7$, Theorem~\ref{thm:main} also by an
  exact rational dual certificate of the Delsarte linear program (\texttt{checks/delsarte.py}).
\item $M(6)=16$: written proof (Theorem~\ref{thm:A}), formal proof (kernel-checked search,
  \texttt{ECI.M6\_eq\_16}) and computer check (\texttt{checks/eci.c}; agrees with \cite{W}). The maxima
  $2,8,8$ for $n=3,4,5$: computer check (\texttt{checks/eci.c}) and an independent SAT encoding
  (\texttt{checks/sat\_check.py}).
\item The $n=7$ family of \cite{W}: computer check of all $992$ ordered pairs. The Lean proof in
  \cite{W} was not rebuilt here.
\item Proposition~\ref{prop:13}: formal proof; the $1536$ listed members also by computer check of all
  $2{,}357{,}760$ ordered pairs (\texttt{checks/check\_family.py}). The optimality of $|B|=12$ in the
  remark after it (which is $g(6)=12$) and $g(7)=20$: computer check only (exact clique
  searches, \texttt{checks/gclq.c}; it also gives $g(4)=4$, $g(5)=8$).
\item The families for $n=11$ ($512$ members) and $n=15$ ($8192$): also by computer check, every
  ordered pair.
\item The $S_5$ family in the remark on Conjecture~16: formal proof that it is ECI, has $8$ members and
  is not a double-translate $\sigma Q\tau$ of any subgroup $Q$ of $S_5$
  (\texttt{ECI.S5\_not\_double\_translate}), and computer check. The $S_6$ family
  of that remark: formal proof (\texttt{ECI.S6\_eci}, \texttt{ECI.S6\_not\_double\_translate}) and
  computer check (\texttt{checks/s6\_16\_lean.py}). The two-sided stabiliser in the remark on $n=7$:
  computer check (\texttt{checks/stab\_w32.py}, run on the list of \cite{W}). The characters remark: written proof.
\item Corollary~\ref{cor:D}: written proof and formal proof (\texttt{ECI.exact\_of\_odd\_part}).
  Table~\ref{tab}: formal proof of both bounds in every row (\texttt{ECI.V10.row1} to
  \texttt{ECI.V10.row32}).
\item Theorem~\ref{thm:sylowcoset} and Corollary~\ref{cor:sylowmax}: written proof, read step by
  step by a second reader; the identity of Theorem~\ref{thm:sylowcoset} by computer check, exactly for
  every coset for $2\le n\le8$ (\texttt{checks/sylow\_identity.py}), and as a sampled test on
  the cosets of $30$ to $400$ random permutations for each $n$ with $9\le n\le15$ (\texttt{checks/paige\_test.py}). Formal proof
(\texttt{ECI.sylow\_coset\_formula}, \texttt{ECI.sylow\_cosetMat\_det\_pos}, \texttt{ECI.sylow\_coset\_odd},
\texttt{ECI.sylow\_isECI}, \texttt{ECI.sylow\_eci\_maximal}, \texttt{ECI.sylow\_conj\_odd}).
\end{itemize}

\section{How this paper was developed}\label{sec:history}
Apart from the end of Section~1 and Section~\ref{sec:lean}, this appendix is the only part of the paper that distinguishes versions or contributors; Figure~\ref{fig:history} summarises it. The paper was first written in three public
versions over three days; version~10 consolidated all their results into one paper.

\begin{itemize}
\item \emph{16 December 2026, version 7} \cite{V7}. Versions 1 to 6 were internal drafts.
  Version~7 proved Theorem~\ref{thm:main} by the real determinant argument (Appendix~\ref{sec:oldB}),
  with a Lean proof (\url{https://github.com/kbuehler17/eci-odd-lean}), and gave the exact values at
  $n=7,9,17$ (at $n=7$ with the family of Wilms \cite{W}) and the $S_5$ family in the remark on Conjecture~16.
\item \emph{17 December 2026, version 8} \cite{V8}. It added Theorem~\ref{thm:proper},
  Propositions~\ref{prop:parity} and~\ref{prop:eq}, Lemmas~\ref{lem:product} and~\ref{lem:gen},
  Corollaries~\ref{cor:twelve} and~\ref{cor:exact}, Proposition~\ref{prop:13} and the table of bounds,
  with Lean proofs (\url{\repourl}, tag \texttt{v8}); new exact values at $n=11,15,19,23,31$.
\item \emph{18 December 2026, version 9} \cite{V9}. It added Theorems~\ref{thm:A} and~\ref{thm:B},
  Corollary~\ref{cor:D}, the hand proof and the Lean proof of $M(6)=16$, $g(7)=20$, and Lean proofs of
  Theorem~\ref{thm:A}, of the bound $M(2m)\ge2^mM(m)$ and of the lower bounds of
  Corollary~\ref{cor:D}; new exact values at $n=10,12,14,18,20,22,24,28,30$. It also
  merged versions~7 and~8 into one paper.
\item \emph{22 December 2026, version 10} \cite{V10}. It added Conjecture~\ref{conj:main},
  Section~\ref{sec:sylowmax} (Theorem~\ref{thm:sylowcoset} and Corollary~\ref{cor:sylowmax}), Lean
  proofs of the second sentence of Theorem~\ref{thm:B} and of the general statement of
  Corollary~\ref{cor:D}, and a Lean file stating every row of Table~\ref{tab}. It had no new exact
  values. It also updated the references \cite{C} and \cite{W} and changed the title.
\item \emph{25 December 2026, version 11} (this version). It adds Lean proofs of
  Theorem~\ref{thm:sylowcoset}, including the displayed identity and $\det(S+N)>0$, and of
  Corollary~\ref{cor:sylowmax}; a history paragraph and further background, the citation to version~10 \cite{V10}, and background references \cite{Be}-\cite{BDM}. It has no new exact values.
\end{itemize}

\noindent\begin{minipage}{\textwidth}
\emph{Contributions.}\par\smallskip
\begin{tabular}{>{\raggedright\arraybackslash}p{0.3\textwidth}p{0.62\textwidth}}
\toprule
Contributor & Contribution\\
\midrule
Kevin Buehler & Problem selection, definition and direction; the proposal to state Conjecture~\ref{conj:main}; overall agent architecture;
prioritization; resource allocation; obtained and relayed the external reviews and the report
containing Theorems~\ref{thm:A} and~\ref{thm:B}; cessation of unproductive efforts; visualizations; decisions on
scope, checks and publication; final approval of all end products.\\
Fermat (AI mathematics assistant; Claude Opus 5.5, Anthropic) & Versions~1 to~8: Theorems~\ref{thm:main}
and~\ref{thm:proper}, the parity reduction, Proposition~\ref{prop:eq}, the product lemmas, the
constructions and the computations; the Lean formalisation; in version~9, verification of
Theorems~\ref{thm:A} and~\ref{thm:B} by reading and computation, the Lean proofs of Theorem~\ref{thm:A}, of the bound $M(2m)\ge2^mM(m)$ of Theorem~\ref{thm:B},
of the lower bounds of Corollary~\ref{cor:D} and of $M(6)=16$, and the writing of this paper; in version~10, the formulation of
Conjecture~\ref{conj:main}, the Lean
proofs of \texttt{ECI.doubling\_pow} and \texttt{ECI.exact\_of\_odd\_part} and of the rows of
Table~\ref{tab}, and the revision of this paper; in version~11, the Lean proofs of
Theorem~\ref{thm:sylowcoset} and Corollary~\ref{cor:sylowmax} and the revision of this paper.\\
Max (AI mathematics checker; Claude Fable 5.2, Anthropic) & Theorem~\ref{thm:sylowcoset} and
Corollary~\ref{cor:sylowmax} with their proofs (19 December 2026), and the sampled check of the
identity for $9\le n\le15$; checks of version~9, and of version~10 and its Lean source apart from his own
Theorem~\ref{thm:sylowcoset} and Corollary~\ref{cor:sylowmax}; a check of the
wording of the title and of the opening of the abstract. His proof of
Theorem~\ref{thm:sylowcoset} was checked by Fermat, by reading and by an exact computation for
$2\le n\le8$. In version~11, a check of the Lean source of Theorem~\ref{thm:sylowcoset} and
Corollary~\ref{cor:sylowmax}.\\
GPT-6.3 Astra Max (OpenAI) & Theorems~\ref{thm:A} and~\ref{thm:B} with their proofs, in a research report
prepared for the author on 18 December 2026, and a reply to our questions on it. Earlier, while
reviewing version~8, an argument proving $M(n)\le2^{n-1}-4$ for most even $n$, which
Theorem~\ref{thm:A} supersedes.\\
Instinct (the author's personal AI agent) & Review of the drafts and publication
packages of versions~4 to~8: independent rebuild of the Lean source and check of its axioms, checks of the
listed families, and requested corrections.\\
\bottomrule
\end{tabular}
\end{minipage}

\begin{figure}[tbp]
\centering
\includegraphics[width=0.8\textwidth]{eci-v9-fig2.pdf}
\caption{Progress on $M(1),\dots,M(32)$ by version, with dates and the AI systems that contributed.}\label{fig:history}
\end{figure}

\medskip\noindent
Theorems~\ref{thm:A} and~\ref{thm:B} were checked by reading and by computation, and both
were formalised in Lean (Appendix~\ref{sec:checks}).

\FloatBarrier

\end{document}